\documentclass[11pt]{article}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\title{Gaussian fluctuations, centering transition and sharp normal correction at the harmonic coupon threshold}
\author{Zackary Loevseth}
\date{December 26, 2026}
\begin{document}
\maketitle
\begin{abstract}
Consider a finite coupon catalog with harmonic mass weights and independent exponential arrival clocks. We establish Gaussian threshold-time fluctuations with all fixed positive absolute moments on the harmonic-weight line of fixed positive activity exponents. In the aligned harmonic case, the first-order center known from earlier work is valid at the fluctuation scale only below threshold fraction $2/3$; at equality it produces a nonzero Gaussian shift and above it divergence in probability. Still for $s=1$, using the deterministic mean-crossing center and exact local variance-over-slope scale, the limiting normal CDF correction is $17\sqrt2(1-x^2)\phi(x)/(108\sqrt A)$, where $A$ is the mean-crossing clock. The Kolmogorov error is asymptotic to $17/(108\sqrt{\pi A})$. A calibrated inverse-exponential-integral center and scale preserve this leading correction. The proof controls intermediate Fourier frequencies of the discrete weighted mass, explicitly preserving strict crossing at ties. Numerical and finite Lean checks support only specified finite identities; the limiting assertions are analytical.
\end{abstract}

\section{Problem and theorem}
Doumas and Spektor \cite{ds} study weighted threshold times for independent exponential arrivals and strict discovery thresholds; their first open problem in Section 10 identifies the aligned critical exponent $s=r=1$ as unresolved in that preprint. Their Theorem 8.3 concerns $0<s<1,0\le r<1$. Here the mass weight exponent remains exactly one; the activity exponent $s>0$ is fixed, not dependent on catalog size. The first-order law in the aligned setting was already established by M\"uller and \v{S}ebek \cite[Theorem 6.3]{ms}. No publication priority is established here.

Let $H_{n,s}=\sum_{i=1}^n i^{-s}$ and $H_n=H_{n,1}$. Fix $\lambda>0$, $0<\theta<1$ and $s>0$. Let $T_i$ be independent exponentials of rate $\lambda i^{-s}/H_{n,s}$, and
\[
 M_n(t)=\frac1{H_n}\sum_{i=1}^n\frac{\mathbf1_{\{T_i\le t\}}}{i},
 \qquad \tau_n=\inf\{t:M_n(t)>\theta\}.
\]
In clock units $u=\lambda t/H_{n,s}$ put $U=\lambda\tau_n/H_{n,s}$ and $Y(u)=H_n M_n(H_{n,s}u/\lambda)$. Let $f=EY$, $V=\operatorname{Var}Y$, $K=\kappa_3(Y)$. Since $f$ increases continuously and strictly from zero to $H_n$, there is a unique $u_0>0$ satisfying $f(u_0)=\theta H_n$. Define
\[
 A=u_0^{1/s},\quad h=\frac{\sqrt{V(u_0)}}{f'(u_0)},\quad
 Z=\frac{U-u_0}{h},\qquad
 v_s=\Gamma(1+1/s)(1-2^{-1/s}).
\]
Write $\Phi,\phi$ for the standard normal CDF and density, $\gamma$ for Euler's constant, and set $c_s=e^{-(1-\theta+1/s)\gamma}$, $B=c_s n^\theta$.

\begin{theorem}\label{thm:main}
As $n\to\infty$ with fixed $s,\theta,\lambda$,
\[
 A\sim B,\quad V(u_0)\sim v_s/A,\quad
 h\sim s\sqrt{v_s}\, A^{s-1/2}.
\]
The variable $Z$ converges in distribution to $N(0,1)$, with convergence of every fixed positive absolute moment and every nonnegative integer moment. The same holds with the displayed equivalent for $h$. At the exact mean-crossing center and local scale put
\[
 b=\frac{K(u_0)}{V(u_0)^{3/2}},\quad
 d=\frac h2\left(\frac{f''(u_0)}{f'(u_0)}-\frac{V'(u_0)}{V(u_0)}\right).
\]
Then uniformly in $x\in\mathbb R$,
\begin{equation}
 \Pr(Z\le x)=\Phi(x)+\phi(x)\left[d x^2-\frac b6(1-x^2)\right]
 +O(A^{-1}).\label{eq:edge}
\end{equation}
The finite coefficients are essential to the stated remainder.

With $B^s$ in place of $u_0=A^s$ and $s\sqrt{v_s}B^{s-1/2}$ as scale, the limit is standard normal if $\theta<2s/(2s+1)$, normal of variance one and mean $c_s^{s+1/2}/(s\sqrt{v_s})$ at equality, and divergence to positive infinity in probability for larger $\theta$.
\end{theorem}

For $s=1$, put $c=e^{(\theta-2)\gamma}$, $B=cn^\theta$. The mass variance at the mean crossing in physical time $t_n=H_n A/\lambda$ is asymptotic to $1/(2AH_n^2)$, and the physical threshold-time variance to $H_n^2A/(2\lambda^2)$. The critical shift is $\sqrt2 e^{-2\gamma}$ at $\theta=2/3$.

\begin{theorem}\label{thm:sharp}
In the aligned case $s=1$,
\begin{align}
 \Pr(Z\le x)&=\Phi(x)+\frac{17\sqrt2}{108\sqrt A}(1-x^2)\phi(x)+o(A^{-1/2}),\label{eq:sharp}\\
 d_K(Z,N(0,1))&\sim\frac{17}{108\sqrt{\pi A}},\qquad EU=A+o(1),\nonumber
\end{align}
uniformly in the CDF argument. Let $E_1(z)=\int_z^\infty e^{-v}\,dv/v$ and
\[
 C_*=nE_1^{-1}((1-\theta)(\log n+\gamma)),\qquad
 h_*=\sqrt{\frac{C_*}2(2e^{C_*/n}-1)}.
\]
The same first correction and sharp Kolmogorov equivalent hold for $(U-C_*)/h_*$. In particular $EU=C_*+o(1)$. The simple scale $h_0=\sqrt{A/2}$ gives the same weak limit, but with $z=A/n$ its CDF instead satisfies
\[
 \Pr((U-A)/h_0\le x)=\Phi(x)+\phi(x)
 \left[\frac{17\sqrt2}{108\sqrt A}(1-x^2)-zx\right]+o(A^{-1/2}+z)
\]
uniformly; for $\theta>2/3$ its Kolmogorov error is asymptotic to $\phi(1)A/n$.
\end{theorem}

\section{Sum estimates, center, scale and transition}
Write $q_i=e^{-u/i^s}$. Independence gives
\begin{align*}
 f(u)&=\sum_{i\le n}(1-q_i)/i,\quad V(u)=\sum_{i\le n}(q_i-q_i^2)/i^2,\\
 K(u)&=\sum_{i\le n}(-q_i+3q_i^2-2q_i^3)/i^3 .
\end{align*}
Put $a=u^{1/s}$ and $S_\alpha(bu)=\sum_{i\le n}i^{-\alpha}e^{-bu/i^s}$ for fixed $\alpha\ge1,b>0$. The continuous summand is unimodal, vanishes at zero by extension and has maximum $O(a^{-\alpha})$. Comparing its right-endpoint sum with the integral by total variation and substituting $v=(a/x)^s$ yields
\begin{equation}
 S_\alpha(bu)=\frac{a^{1-\alpha}}s
 \int_{(a/n)^s}^\infty v^{(\alpha-1)/s-1}e^{-bv}\,dv+O(a^{-\alpha}).
 \label{eq:sum}
\end{equation}
When $\alpha>1$, $a\to\infty,a/n\to0$, the integral tends to $\Gamma((\alpha-1)/s)b^{-(\alpha-1)/s}$. All uses in a fixed multiplicative window are uniform. For $\alpha=b=1$ trapezoid quadrature of $a^{-1}g(x/a)$ with $g(y)=y^{-1}e^{-y^{-s}}$ gives
\begin{equation}
 S_1(u)=s^{-1}E_1((a/n)^s)+O(n^{-1}+a^{-2}).\label{eq:s1}
\end{equation}
Indeed $\|g''\|_1<\infty$ by exponential decay at zero and $O(y^{-3})$ decay at infinity; the integrated absolute second derivative of the profile is $O(a^{-2})$. The endpoint adjustment is $e^{-(a/n)^s}/(2n)$.

Using $H_n=\log n+\gamma+O(n^{-1})$ and the expansion $E_1(z)=-\gamma-\log z+z+O(z^2)$ \cite{dlmf}, the residual $S_1((kB)^s)-(1-\theta)H_n=-\log k+o(1)$ for fixed $k>0$. Comparing $k<1$ and $k>1$ brackets $A/B$ at one and proves $A\sim B$. Let
\[
 C=n[E_1^{-1}(s(1-\theta)H_n)]^{1/s}.
\]
The same argument gives $C\sim B$, and differentiating the continuous approximation in $a$ gives $-e^{-(a/n)^s}/a$. Thus \eqref{eq:s1} and the mean value theorem yield $A-C=O(A/n+A^{-1})=o(1)$ (a radius statement).

The expansion at $A$ gives
\[
 \log(A/B)=\frac1s(A/n)^s+
 O((A/n)^{2s}+n^{-1}+A^{-2}).
\]
With $z=(B/n)^s$, exponentiation first bounds the relative deviation and then permits substitution, giving
\begin{equation}
 (A/B)^s=1+z+O(z^2+n^{-1}+B^{-2}).\label{eq:center}
\end{equation}
On $I=[u_0/2,3u_0/2]$, uniformly by \eqref{eq:sum},
\[
 f'(u)=S_{1+s}(u)\sim\frac1{su},\quad
 f''(u)=-S_{1+2s}(u)\sim-\frac1{su^2},\quad V(u)\sim v_s/a.
\]
Here $V=S_2(u)-S_2(2u)$. Thus $h\sim s\sqrt{v_s}A^{s-1/2}$ and $h/u_0\asymp A^{-1/2}$. Dividing the center difference in \eqref{eq:center} by $s\sqrt{v_s}B^{s-1/2}$ gives
\[
 \frac{c_s^{s+1/2}}{s\sqrt{v_s}}\,
 n^{\theta/2-s(1-\theta)}(1+O(z))+o(1).
\]
The sign of the exponent determines the three alternatives once the CLT is established; at $s=1$, $v_1=1/2$ gives the stated shift.

\section{Gaussian convergence and moments}
Let $X_i=i^{-1}(\mathbf1_{\{T_i\le H_{n,s}u/\lambda\}}-(1-q_i))$. For integers $j\ge2$, uniformly on $I$,
\begin{equation}
 \sum_i E|X_i|^j\le S_j(u)=O(A^{1-j}).\label{eq:mom}
\end{equation}
The independent-summand Berry--Esseen theorem gives an $O(A^{-1/2})$ normal CDF approximation for $W(u)=(Y(u)-f(u))/\sqrt{V(u)}$. Crucially the strict crossing identity is
\[
 \{U\le u\}=\{Y(u)>\theta H_n\}.
\]
It holds including ties and endpoint arrivals. For $u=u_0+hx\in I$, write
\[
 R(x)=\frac{f(u)-f(u_0)}{\sqrt{V(u)}}.
\]
The derivative estimates above with $V'=O(A^{-1}/u_0)$ give $R=x+O(x^2/\sqrt A)$ with the sign of $x$ and $|R|\asymp|x|$. Hence $|\Phi(R)-\Phi(x)|\le Cx^2e^{-cx^2}/\sqrt A$. Subtracting the right-continuous mass CDF at the threshold gives the normal approximation for $Z$ uniformly on the local window. At its two endpoints $|x|\asymp\sqrt A$; monotonicity of the true CDF and the normal tail bound extend it to all $x$.

For a fixed positive integer $k$, expand the even moment $E(\sum_i X_i)^{2k}$. No singleton indices survive. A multiplicity pattern of $\ell\le k$ distinct indices with all exponents $j_i\ge2$ contributes $O(A^{\ell-2k})$ by \eqref{eq:mom}, allowing repeated indices in the absolute bounds. Thus the moment is $O_k(A^{-k})$ uniformly on $I$. The exact event identity and mean gap at $u_0\pm hx$ imply
\[
 \Pr(|Z|>x)\le C_k x^{-2k},\qquad
 1\le x\le u_0/(2h).
\]
The outside-window probability is $O_k(A^{-k})$ for every $k$. To bound magnitude there, the crossing is at most the maximum of the rescaled exponential times; for any $r>0$,
$EU^{2r}\le \Gamma(2r+1)\sum i^{2rs}$. Therefore $E|Z|^{2r}$ is polynomially bounded in $n$, also when $h$ shrinks. Cauchy--Schwarz and $A\asymp n^\theta$ make the outer $r$-th moment contribution tend to zero using sufficiently large $k$. Integrating the inner tail with $2k>r$ and using larger moments yields uniform integrability at every fixed positive order, proving moment convergence. This and \eqref{eq:center} complete the CLT and centering-transition claims.

\section{A uniform first correction for the discrete mass}
Put $\beta(u)=K(u)/V(u)^{3/2}=O(A^{-1/2})$. We prove
\begin{equation}
 \Pr(W(u)\le y)=G_u(y)+O(A^{-1}),\qquad
 G_u(y)=\Phi(y)+\tfrac{\beta(u)}6(1-y^2)\phi(y),
 \label{eq:mass}
\end{equation}
uniformly on $I$ and over $y\in\mathbb R$. A smoothing argument explicitly accommodates discrete mass and signed approximation densities.

For a CDF $F$ with finite first absolute moment and differentiable signed approximation $G$ with the same limits at infinity, bounded derivative $M$ in absolute value and $\int(1+|y|)|G'(y)|dy<\infty$, use Fourier transforms $\psi_F,\psi_G$ of their measures with sign convention $e^{ity}$. Then
\begin{equation}
 \|F-G\|_\infty\le C\left(
 \int_{-T}^T\frac{|\psi_F(t)-\psi_G(t)|}{|t|}\,dt+\frac MT\right).
 \label{eq:smooth}
\end{equation}
Indeed take the even probability kernel $k(y)$ proportional to $(\sin(y/4)/(y/4))^4$ with transform supported on $[-1,1]$ by fourfold convolution. The moment hypotheses give $D=F-G\in L^1$. Integrating by parts and Fourier-inverting its convolution with $k_T(y)=Tk(Ty)$ bounds the convolution sup norm by the displayed integral divided by $2\pi$. Fix $L$ with $p=\int_{-L}^{L}k>1/2$. At $y+L/T$, the central part is at least $p(D(y)-2LM/T)$ by monotonicity of $F$; the rest is at least $-(1-p)\|D\|_\infty$. At $y-L/T$ the inequalities reverse for the negative extremum. Taking suprema and dividing by $2p-1$ gives \eqref{eq:smooth}. This does not require $G$ to be monotone.

For \eqref{eq:mass}, $G'_u=\phi[1+\beta(u)(y^3-3y)/6]$ has uniformly bounded sup norm and transform $e^{-t^2/2}(1+\beta(u)(it)^3/6)$. Set $T=A$. For $\xi_i=X_i/\sqrt{V(u)}$ and $v_i=E\xi_i^2$, $\sum v_i=1$, $\max v_i=O(A^{-1})$ by maximizing $i^{-2}e^{-u/i^s}/V(u)$, and $\sum E\xi_i^4=O(A^{-1})$. On $|t|\le A^{1/8}$ each factor differs from one by at most $t^2v_i/2$. Logarithmic expansion gives
\[
 \log\psi_F(t)=-t^2/2+\beta(u)(it)^3/6+O(t^4/A).
\]
The logarithm remainder uses $\sum v_i^2=O(A^{-1})$ and the fourth absolute moments. Exponentiating bounds the transform difference by $Ce^{-t^2/2}(t^4+t^6)/A$, whose smoothing integral is $O(A^{-1})$.

For the rest of the Fourier range restrict the Bernoulli product to the block $A\le i\le2A$, present eventually because $A/n\to0$. There $q_i(1-q_i)$ stays bounded below by a positive constant. The Bernoulli modulus squared is $1-4q_i(1-q_i)\sin^2(t/(2i\sqrt V))$, so
\[
 |\psi_F(t)|\le\exp\{-c\sum_{A\le i\le2A}\sin^2(w A/i)\},
 \qquad w=|t|/(2A\sqrt V)\asymp |t|/\sqrt A .
\]
For $w\le1$ the sum is at least $cAw^2\ge c't^2$. For $w\ge1$, $|t|\le A$, its average with denominator $A$ is
$\int_1^2\sin^2(w/y)\,dy+O((1+w)/A)$ by the derivative and rounded endpoint bounds. The integral has positive infimum for $w\ge1$ by continuity, strict positivity, and limit $1/2$ (substitute $v=1/y$ and integrate the cosine term by parts). The error is $O(A^{-1/2})$. Thus between $A^{1/8}$ and $A$ the modulus is bounded by $\exp(-c\min(t^2,A))$. The comparison transform is also negligible there. Formula \eqref{eq:smooth} proves \eqref{eq:mass}, including every mass atom.

\section{Inversion, sharp constant and calibrated scale}
Differentiation in \eqref{eq:sum} gives on $I$
\[
 f^{(j)}=O(u_0^{-j})\ (1\le j\le3),\quad
 V^{(j)}=O(A^{-1}u_0^{-j})\ (0\le j\le2),\quad
 K^{(j)}=O(A^{-2}u_0^{-j})\ (0\le j\le1).
\]
Consequently $(V^{-1/2})^{(j)}=O(\sqrt A\,u_0^{-j})$ for $j=0,1,2$ and $\beta'=O(A^{-1/2}/u_0)$. Expansion at $u_0$ gives
\[
 R=x+dx^2+O(|x|^3/A),\quad \beta(u)=b+O(|x|/A),\quad
 d,b=O(A^{-1/2}).
\]
The exact event identity gives $\Phi(R)-\beta(u)(1-R^2)\phi(R)/6+O(A^{-1})$ by \eqref{eq:mass}. Every point between $R$ and $x$ has magnitude comparable to $|x|$ and the same sign. Taylor expansion therefore controls all errors by a fixed polynomial in $|x|$ times $Ce^{-cx^2}/A$, proving \eqref{eq:edge} on $I$. Monotonicity at the endpoints extends it to all $x$; the approximant tails there are exponentially small.

By \eqref{eq:sum}, $f''/f'\sim-1/u_0$ and $V'/V\sim-1/(su_0)$. Also $K=-S_3(u_0)+3S_3(2u_0)-2S_3(3u_0)$, giving
\begin{align*}
 \sqrt A\,d&\longrightarrow (1-s)\sqrt{v_s}/2,\\
 \sqrt A\,b&\longrightarrow
 \frac{\Gamma(2/s)}{s v_s^{3/2}}(-1+3\cdot2^{-2/s}-2\cdot3^{-2/s}).
\end{align*}
For $s=1$ the former vanishes and the latter equals $-17\sqrt2/18$. The profile $|(1-x^2)\phi(x)|$ reaches its maximum at zero (the competing extrema at $\pm\sqrt3$ have relative magnitude $2e^{-3/2}<1$). This proves \eqref{eq:sharp} and the sharp Kolmogorov constant. Integrating \eqref{eq:edge} over $|x|\le A^{1/4}$ gives integrated remainder $O(A^{-3/4})$; uniform fourth moments control remaining integrated tails by the same order. Since $\int x^2\phi(x)dx=1$ and $\int(1-x^2)\phi(x)dx=0$, one obtains $EZ=-d+O(A^{-3/4})$. For $s=1$, $h\asymp\sqrt A$ and $d=o(A^{-1/2})$ imply $EU=A+o(1)$.

For $s=1$, the radius $C=nE_1^{-1}((1-\theta)H_n)$ satisfies $A-C=o(1)$. Replacing $H_n$ by $\log n+\gamma$ changes $C$ by $O(A/n)$; hence $A-C_*=o(1)$. The sum estimates give $f'(A)=e^{-A/n}/A+O(A^{-2})$ and $V(A)=f'(A)-f'(2A)$. Therefore
\[
 h^2=\frac A2(2e^{A/n}-1)(1+O(A^{-1})),\qquad h_*/h=1+O(A^{-1}).
\]
The normalized intercept displacement is $(C_*-A)/h=o(A^{-1/2})$ and the scale change affects the CDF only by $O(A^{-1})$ uniformly, by bounded Gaussian and correction-profile derivatives after multiplication by their arguments. This proves the calibrated first correction. For $h_0=\sqrt{A/2}$, $h_0/h=1-z+O(z^2+A^{-1})$ with $z=A/n$. Taylor expansion under this scale change yields the additional term $-zx\phi(x)$ and the simple-scale assertion of Theorem~\ref{thm:sharp}, distinct from the $B$-centering transition.

\section{Finite checks and scope}
The frozen aligned-case computation independently matches 84 exact strict-crossing CDF polynomials and first two mass moments at sizes $n=1,\ldots,10$, including equality thresholds. The independent review uses a Boolean subset M\"obius transform on survival indicators and matches all 84 polynomials, including 46 cases admitting an exact tie, and both raw mass moments at all ten sizes. At $n=2,\theta=2/3$ the exact CDF in $z=e^{-u/2}$ is $(1-z)(1-z^2)$. The original deterministic numerical checks on 16 specified grid rows agreed across two algorithms to worst relative discrepancy $2.1\times10^{-15}$ on seven primary quantities. Independent review at 65-digit working precision checked all 176 printed entries and separately verified the 32 roots by finite sums and quadrature. It found two last-place differences in derived $A-C$ at $n=65536$, within stated replay tolerances. Corrected ten-significant-digit renderings are:
\begin{center}
\begin{tabular}{rrr}
\toprule
$\theta$ & Archived display & Independent corrected display\\
\midrule
$1/2$ & 0.000823040403 & 0.0008230404031\\
$2/3$ & 0.005811215138 & 0.005811215139\\
\bottomrule
\end{tabular}
\end{center}
These are numerical checks only, not interval-arithmetic certificates or evidence of a limit. No simulations or new grid calculations are performed for this manuscript. The archived review reproduced the original output byte for byte including finite Lean 4.37.1 lemmas for weighted Bernoulli centered moments and finite strict-crossing equivalence. A separate companion uses Lean 4.37.0-rc1 and pinned Mathlib to check the first through fourth weighted Bernoulli moment identities, the integer-mass strict-crossing equivalence, and its extension to arbitrary linearly ordered arrival times with nonnegative real masses. These are exact finite identities. The probabilistic interpretation, Gaussian limits, asymptotic moment, uniform Fourier and calibration arguments are not Lean-formalized.

The earlier inversion principle and mass normality criterion \cite{ds} already provide a route to the basic CLT once local harmonic estimates are established. The first-order aligned constant is known \cite{ms}; this refinement concerns the precision demanded by fluctuation scale. Fixed-law summable missing-mass settings and equal-size object occupancy problems are not the triangular harmonic array here. Classical quadrature, Berry--Esseen and Fourier smoothing are not claimed as novel. Literature searches were incomplete and do not certify priority.

This manuscript covers only harmonic mass weights $1/(iH_n)$ with fixed activity exponent $s>0$. The separately archived analytical note for diffuse power weights $0\le r<1$ is outside the frozen original test and has not been independently verified as a separate result for this submission; no such extension is asserted here. There is no result for $r>1$, varying parameters, a discrete draw clock or a limit uniform as activity tends to zero.

\paragraph{Data and verification.}
The original research archive contains the exact computational checks and separate review logs. The accompanying Lean source checks specified finite identities; the paper gives the analytical arguments for the limiting results.

\paragraph{Author contribution and AI workflow.}
I designed the AI orchestration, including the instructions, research and verification steps. OpenAI GPT models assisted with the mathematical arguments, numerical checks, manuscript preparation and Lean formalization. Separate AI-assisted reviewers checked the arguments and computations. The Lean companion is limited to the named finite statements; the analytical results are not formally certified.

\section*{Public Lean source and mechanical verification}
The companion contains 12 named theorem statements, with precise hypotheses and limitations in its repository. The immutable \href{https://github.com/ZackaryLoevseth/q22-harmonic-coupon-lean/tree/7fdff8ec0f36b513fce222d164de0f1a3c620c75}{Lean source} and \href{https://github.com/ZackaryLoevseth/q22-harmonic-coupon-lean/actions/runs/52159089931}{full mechanical preflight run} give the exact verification record. The formalization covers only its stated components, not the entire manuscript.


\begin{thebibliography}{9}
\bibitem{ds} Doumas and Spektor, arXiv:2612.33611v1, 20 December 2026, especially Lemma 2.3, Theorem 7.4, Theorem 8.3, and Section 10 (p.~24).
\href{https://arxiv.org/abs/2612.33611v1}{Versioned record}.
\bibitem{ms} M\"uller and \v{S}ebek, arXiv:2607.08551v1, 9 July 2026, Lemma 6.1, Theorem 6.3 and Section 9.
\href{https://arxiv.org/abs/2607.08551v1}{Versioned record}.
\bibitem{dlmf} NIST Digital Library of Mathematical Functions, Eq.~6.6.2,
\href{https://dlmf.nist.gov/6.6#E2}{exponential integral expansion}.
\end{thebibliography}
\end{document}